\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}

\setlist{itemsep=1pt,topsep=3pt}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\abs}[1]{\lvert #1\rvert}

\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\osc}{\operatorname{osc}}

\newcommand{\Ot}{\tilde O}

\title{Exact Uniform Sampling of a Maximal Independent Set\\ on Trees in the LOCAL Model}
\hypersetup{pdftitle={Exact Uniform Sampling of a Maximal Independent Set on Trees in the LOCAL Model},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We study how to sample a uniformly random maximal independent set of an $n$-vertex tree in the LOCAL model. For unrooted trees of any degree we give a randomized algorithm that runs for $O(\log^2 n\cdot\log^* n)$ rounds, and for rooted trees one that runs for $O(\log n\cdot\log^* n)$ rounds. Each vertex also outputs a local failure flag; some flag is raised with probability at most $n^{-c}$, and conditioned on no flag the output is exactly uniform. With a known perfect simulation theorem, the flags can be removed, which gives a zero-error sampler that runs for polylogarithmically many rounds with high probability. This answers a question on whether a uniformly random maximal independent set on trees can be sampled in a polylogarithmic number of rounds. The proof has two ingredients: a decay lemma in the Hilbert metric for five consecutive vertices of a path, and a decomposition of the tree into well separated groups of small diameter.
\end{abstract}

\section{Introduction}

The network is an $n$-vertex tree $T$ of any degree in the LOCAL model, where messages are unbounded. The vertices know $n$ and have unique identifiers from $[n^{O(1)}]$. A \emph{uniform maximal independent set} (MIS) is a uniformly random vertex set that is independent and dominating. The indicator $\sigma_v\in\{0,1\}$ says whether $v$ belongs to it.

\subsection*{Results}

\begin{theorem}[unrooted trees]\label{thm:unrooted}
For every $c>0$ there is a randomized LOCAL algorithm that runs for $O(\log^2 n\cdot\log^* n)$ rounds and lets every vertex $v$ output $\sigma_v\in\{0,1\}$ and a flag $F_v\in\{0,1\}$ such that $\Pr(\text{some }F_v=1)\le n^{-c}$ and, conditioned on all flags being $0$, $\sigma$ is exactly a uniformly random maximal independent set of $T$.
\end{theorem}

\begin{theorem}[rooted trees]\label{thm:rooted}
If every vertex knows its parent, $O(\log n\cdot\log^* n)$ rounds give the same guarantee.
\end{theorem}

\begin{corollary}[zero error]\label{cor:zero}
The flags can be removed with the perfect simulation of~\cite[Theorem~6]{FJY}, which has no degree assumption. Taking the success probability bound $1/2$ there, the output is exactly a uniform MIS and, with probability at least $1-\varepsilon$, the algorithm terminates within the round bound above times $\Ot(\log^6 n\cdot\log^6(1/\varepsilon))$. This is $\operatorname{polylog}n$ rounds for $\varepsilon=n^{-O(1)}$.
\end{corollary}

This answers the question stated in~\cite[Section~1.2]{DSV}, whether a uniformly random MIS on trees can be sampled in a polylogarithmic number of rounds.

\subsection*{Comparison}

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.22\textwidth}>{\raggedright\arraybackslash}p{0.28\textwidth}>{\raggedright\arraybackslash}p{0.42\textwidth}@{}}
\toprule
Network & Previous best bound & This paper\\
\midrule
unrooted trees, any degree & no polylogarithmic bound, to our knowledge & $O(\log^2 n\cdot\log^* n)$ with local failure flags; $\operatorname{polylog}n$ with zero error, implied by~\cite{FJY}\\
rooted trees, any degree & no polylogarithmic bound, to our knowledge & $O(\log n\cdot\log^* n)$ with local failure flags\\
paths & $\Omega(\log n)$ lower bound~\cite{FSY} & covered by the bounds above\\
\bottomrule
\end{tabular}
\caption{Exact uniform MIS sampling in the LOCAL model.}
\end{table}

For general graphs of constant degree, sampling a uniformly random MIS needs $\Omega(\mathrm{diam})$ rounds~\cite{FSY}; that bound does not apply to trees. Already on paths $\Omega(\log n)$ rounds are needed~\cite{FSY}.

Polylogarithmic exact samplers are given in~\cite[Corollary~2]{FJY} for a class of local Gibbs distributions with bounded maximum degree and local admissibility. The uniform MIS on trees is a different setting: it is not locally admissible. On a path $x$, $v$, $w$ the pinning $x=0$, $w=1$ satisfies every constraint that involves only pinned vertices, but has no valid extension, since $x$ needs $v$ in the set and $v$ is adjacent to $w$.

\subsection*{Organization and verification}

Section~\ref{sec:decay} proves the decay lemma. Section~\ref{sec:sampler} gives an exact sampler for any tree with a suitable decomposition, and Section~\ref{sec:decomp} computes the decomposition and proves the theorems. The results are proved on paper and are not formalized in Lean. The decay lemma rests on an exact integer certificate, and further steps are covered by exact or numerical script checks (Section~\ref{sec:checks}). The classical tools are the Birkhoff--Hopf theorem~\cite{Birkhoff,Hopf} and Cole--Vishkin colouring~\cite{CV}. The model is LOCAL with unbounded messages, and nothing is claimed for CONGEST. The network is a tree. The failure flags are local, and the zero-error form relies on~\cite[Theorem~6]{FJY}.

\section{The decay lemma}\label{sec:decay}

Root $T$ at a vertex $v$. For the subtree of a vertex $u$ let $A,B,C$ count the configurations in which $u$ is in the set, $u$ is out and dominated by a child, and $u$ is out and not yet dominated. Over the children $s$ of $u$,
\[A=\prod(B_s+C_s),\qquad B=\prod(A_s+B_s)-\prod B_s,\qquad C=\prod B_s.\]
A \emph{pin} at a vertex is any nonnegative linear map applied to its vector $(A,B,C)$. Pins cover fixing its state and marking it as dominated from outside, $(A,B,C)\mapsto(0,B+C,0)$. An unpinned vertex has $C\le A$.

Let $v_0,v_1,\dots$ be a path, with $v_{i+1}$ a child of $v_i$, and let $K_1=\prod(B_s+C_s)$, $K_2=\prod(A_s+B_s)$ and $K_3=\prod B_s$ over the children $s$ of $v_i$ off the path. The vector $m_i$ of $v_i$ (before a pin at $v_i$) is then
\[m_i=\begin{pmatrix}0&K_1&K_1\\K_2&K_2-K_3&0\\0&K_3&0\end{pmatrix}m_{i+1},\]
and for $K_2>0$ this matrix is $K_2\,M(r_i,t_i)$ with $r_i=K_1/K_2$, $t_i=K_3/K_2$ and
\[M(r,t)=\begin{pmatrix}0&r&r\\1&1-t&0\\0&t&0\end{pmatrix}.\]
Always $t\le r$ and $t\le1$. Call $v_i$ \emph{regular} if neither $v_i$ nor a neighbour of $v_i$ off the path is pinned. Then $0\le t_i\le r_i\le1$.

On the cone of nonnegative vectors, $d_H(x,y)=\log\max(x_i/y_i)-\log\min(x_i/y_i)$ is the Hilbert metric (infinite if the supports differ), and
\[\Delta(P)=\max\log\frac{P_{ik}P_{jl}}{P_{il}P_{jk}},\]
taken over the nonzero rows and columns, is the projective diameter of a nonnegative matrix $P$.

\begin{lemma}\label{lem:decay}
Let $P=M(r_0,t_0)M(r_1,t_1)\cdots M(r_4,t_4)$ with $r_0\ge0$, $t_0\in[0,1]$ and $0\le t_i\le r_i\le1$ for $i=1,\dots,4$. Then $P_{ik}P_{jl}\le2P_{il}P_{jk}$ for all nonzero rows $i,j$ and all $k,l$. Hence the block of $P$ on its nonzero rows and columns is positive and $\Delta(P)\le\log2$.
\end{lemma}

\begin{proof}
The factor $r_0$ multiplies the first row of $P$ and no other. It cancels in every cross ratio, so take $r_0=1$ (if $r_0=0$ the first row vanishes, and the ratios between the other rows are unchanged). Substitute $r_i=t_i+(1-t_i)u_i$ with $(t_0,\dots,t_4,u_1,\dots,u_4)\in[0,1]^9$. Every entry of $P$ is multilinear in these nine variables, so each of the $36$ polynomials $2P_{il}P_{jk}-P_{ik}P_{jl}$ ($i\ne j$, $k\ne l$) has degree at most $2$ in each variable. The script \path{sim/bern.py} expands each of them in the tensor Bernstein basis of degree $(2,\dots,2)$ in exact integer arithmetic. All coefficients are nonnegative, so the polynomials are nonnegative on the cube. For positivity, suppose that $P_{ik}=0$ although row $i$ and column $k$ are nonzero. Pick $l$ with $P_{il}>0$ and $j$ with $P_{jk}>0$. Then $P_{jk}P_{il}>0=2P_{jl}P_{ik}$, against the inequality.
\end{proof}

The bound is sharp: for the bare path ($r=t=1$), the matrix $M^5$ has $\Delta=\log2$, while $M^4$ has infinite projective diameter.

\begin{corollary}\label{cor:windows}
Let $v_0,\dots,v_\ell$ be a path in a tree with arbitrary pins that contains $q\ge1$ disjoint windows $\{s,\dots,s+4\}$, $s+4<\ell$, such that $v_{s+1},\dots,v_{s+4}$ are regular. For any two feasible boundary conditions that differ only in the subtree of $v_\ell$ (away from $v_0$),
\[d_H(m_0,m_0')\le\log2\cdot\tau^{q-1},\qquad\text{where }\tau=\tanh\Bigl(\frac{\log2}{4}\Bigr)=3-2\sqrt2.\]
\end{corollary}

\begin{proof}
By the Birkhoff--Hopf theorem~\cite{Birkhoff,Hopf}, a nonnegative matrix $P$ satisfies $d_H(Px,Py)\le\Delta(P)$ for all $x,y\ge0$ with $Px,Py\ne0$, and $d_H(Px,Py)\le\tanh(\Delta(P)/4)\,d_H(x,y)$ when $d_H(x,y)$ is finite. The window farthest from $v_0$ therefore brings the distance to at most $\log2$, and each further window multiplies it by at most $\tau$, by Lemma~\ref{lem:decay}. All other factors are nonnegative matrices or pins, which do not expand $d_H$. If $K_2=0$ at the first vertex of a window, its map has rank one and the distance becomes $0$. At a regular vertex $K_2>0$ for feasible boundary conditions.
\end{proof}

\section{An exact sampler from a separated decomposition}\label{sec:sampler}

A \emph{separated decomposition} with parameters $(L,R)$ is a set $W\subseteq V$ split into groups, such that
\begin{enumerate}[(D1)]
\item every group has weak diameter at most $R$ and every component $K$ of $T-W$ has radius at most $R$, and
\item distinct groups are at distance at least $L$.
\end{enumerate}
A \emph{port} is a vertex of a component $K$ with a neighbour in $W$. If $L\ge3$, every port is adjacent to exactly one group.

The \emph{port data} of a port $p$ is $z_p=(\sigma_p,[\text{some neighbour of $p$ in $W$ is in the set}])$, one of $(1,0)$, $(0,1)$, $(0,0)$. For a component $K$ let $f_K(z_K)$ be the number of assignments to its other vertices that satisfy independence and domination at all vertices of $K$. For a group $G$ let $x_G$ be the assignment on $G$ and the ports adjacent to $G$, and let $w_G(x_G)$ indicate that the constraints at the vertices of $G$ and on the edges from $G$ to its ports hold. Then the number of maximal independent sets is
\[\sum_x\prod_Gw_G(x_G)\prod_Kf_K(z_K(x)).\]

\begin{lemma}\label{lem:paths}
Let $L\ge6$. Every path in $K$ between ports adjacent to different groups contains at least $L-5$ consecutive vertices at distance at least $3$ from $W$. These vertices are regular when the pins sit on ports, so the path has at least $q^*=\floor{(L-5)/5}$ disjoint windows as in Corollary~\ref{cor:windows}, in either direction.
\end{lemma}

\begin{proof}
Call a path vertex bad if it is within distance $2$ of $W$. A bad vertex is within distance $2$ of exactly one group, and the two ends belong to different ones. Take consecutive bad vertices at positions $a<b$, with no bad vertex between them, that belong to different groups. Their witnesses in $W$ are at least $L$ and at most $(b-a)+4$ apart, so $b-a-1\ge L-5$.
\end{proof}

\begin{lemma}\label{lem:support}
Let ports of $K$ adjacent to different groups be at distance at least $4$. Suppose that for every group $G$ the partial port data $z_{K,G}$ on some of the ports adjacent to $G$ extends to a valid configuration of $K$. Then all these partial data extend simultaneously.
\end{lemma}

\begin{proof}
Fix a witness configuration for each $G$. Let $I$ be the ports pinned to $(1,0)$ and $F$ the ports pinned to $(0,1)$ or $(0,0)$. For every port $p$ pinned to $(0,0)$ pick a neighbour $y_p$ in $K$ that is in the set in the witness, and let $Y$ be the set of these. Within one group, $I\cup Y$ is independent and disjoint from $F$, because the witness shows it. Vertices of $I\cup Y$ from different groups are within distance $1$ of ports at distance at least $4$, so they are distinct and non-adjacent, and none lies in $F$. Let $J$ be a maximal independent set of $K-F$ that contains $I\cup Y$. Every vertex of $K-F$ is in $J$ or has a neighbour in $J$, every $(0,0)$ port $p$ is dominated by $y_p$, and every $(0,1)$ port is dominated from outside.
\end{proof}

\begin{theorem}\label{thm:sampler}
Let every vertex know a separated decomposition with parameters $(L,R)$ and $L\ge10$. There is an $O(R)$-round LOCAL algorithm with outputs $\sigma_v$ and flags $F_v$ such that, conditioned on no flag, $\sigma$ is exactly a uniform MIS, and $\Pr(\text{some }F_v=1)\le n^2\log2\cdot\tau^{q^*-1}$.
\end{theorem}

In particular, the choice $L=\ceil{5(c+2)\ln n/\ln(1/\tau)}+15=O(\log n)$ gives failure probability at most $n^{-c}$.

\begin{proof}
\emph{Algorithm.} Let $g_{K,G}(z_{K,G})$ be the sum of $f_K(z_K)$ over the data of the ports of $K$ that are not adjacent to $G$. Let $q_G(x_G)$ be proportional to $w_G(x_G)\prod g_{K,G}$ over the components $K$ with a port adjacent to $G$. Let $\rho_K=f_K/\prod_Gg_{K,G}$, and let $C_K$ be the maximum of $\rho_K$ over those $z_K$ with all factors $g_{K,G}$ positive.
\begin{enumerate}
\item Each group samples $x_G$ from $q_G$, independently.
\item Each component $K$ accepts with probability $\rho_K(z_K)/C_K$; otherwise its vertices raise their flags.
\item Each accepting component samples its other vertices uniformly among the completions of $z_K$.
\end{enumerate}
All steps use information within distance $O(R)$.

\emph{Exactness.} For $q(x)=\prod_Gq_G(x_G)>0$ the product $q(x)\prod_K\rho_K/C_K$ is proportional to $\prod_Gw_G\prod_Kf_K$, the law of $x$ under the uniform MIS. Where this law is positive, $w_G>0$ and $g_{K,G}\ge f_K>0$, so $q(x)>0$. Hence $x$, conditioned on acceptance, has the right law, and step~3 samples the exact conditional law.

\emph{Failure probability.} Let $\osc_K$ be the difference between the maximum and the minimum of $\log\rho_K$ over those $z_K$ with all $g_{K,G}>0$. By Lemma~\ref{lem:support}, $f_K>0$ on this set, and $\Pr(\text{no flag})\ge\prod_K\exp(-\osc_K)$. Fix $K$, let $\mu$ be the law of the port data proportional to $f_K$, and order the ports $p_1,\dots,p_M$. Since $g_{K,G}$ is proportional to the marginal of $\mu$ on the ports of $G$, the chain rule gives $\log\rho_K(z)=\mathrm{const}+\sum_jT_j$ with
\[T_j=\log\mu(z_j\mid A_j)-\log\mu(z_j\mid A_j^{\mathrm{own}}),\]
where $A_j$ is the data of $p_1,\dots,p_{j-1}$ and $A_j^{\mathrm{own}}$ its part on ports of the same group as $p_j$. Pass from $A_j^{\mathrm{own}}$ to $A_j$ by adding the other ports $p$ one at a time. In a step from a conditioning set $\mathcal B$ to $\mathcal B$ with $z_p$ added, $\mu(z_j\mid\mathcal B)$ is a mixture of $\mu(z_j\mid\mathcal B,y)$ over the values $y$ of $p$ that are feasible with $\mathcal B$. So the step changes the logarithm by at most the largest $d_H$ between the laws $\mu(\cdot\mid\mathcal B,y)$ over such $y$. By Lemma~\ref{lem:support} every conditioning set used here is feasible together with $z_j$. The law of $z_j$ is the image $(A,B+C,B)$ of the vector of $p_j$, with $K$ rooted at $p_j$. Changing $y$ changes only the messages along the path from $p$ to $p_j$, which has $q^*$ windows by Lemma~\ref{lem:paths}. By Corollary~\ref{cor:windows} one step costs at most $\delta=\log2\cdot\tau^{q^*-1}$. Therefore $\osc_K$ is at most $2\delta$ times the number of pairs of ports of $K$ in different groups. There are at most $n^2/2$ such pairs over all $K$, so $\Pr(\text{some flag})\le1-\exp(-n^2\delta)\le n^2\delta$.
\end{proof}

\section{Computing a decomposition}\label{sec:decomp}

A set of \emph{levels} is grouped as follows. The key of a level vertex $z$ is $(a,b)$, where $a$ is its nearest proper level ancestor and $b$ the child of $a$ towards $z$; level vertices without a level ancestor in the same rooted tree form one top group. If consecutive levels along root paths are at least $L$ apart, distinct groups are at distance at least $L$: a path between them passes through the key vertex of one of them, or joins a vertex to a level ancestor.

\subsection{Rooted trees}

\begin{lemma}\label{lem:rooted}
If every vertex knows its parent, a level set $W$ with gaps of at least $L$ along every root path, such that every vertex has an ancestor or itself in $W$ within distance $16L$, can be computed in $O(L\log^* n)$ rounds.
\end{lemma}

\begin{proof}
For a rooted forest $F$ with a proper $3$-colouring define $S(F)$ as the set of the following vertices: the roots; the vertices of colour $2$ whose parent is not a root and has colour $3$, and whose grandparent does not have colour $1$; and the vertices of colour $1$ whose parent is neither a root nor of the previous kind. No vertex of $S(F)$ has its parent in $S(F)$, and every vertex has an ancestor or itself in $S(F)$ within $4$ steps; this is a finite case check (\path{sim/sf_check.py}). Let $W_0=V$. For $i\ge0$ let $H_i$ be the forest on $W_i$ that joins a vertex to its nearest proper ancestor in $W_i$ if that is within distance $2^{i+1}$, colour it with $3$ colours in $O(\log^* n)$ virtual rounds~\cite{CV}, and let $W_{i+1}=S(H_i)$. By induction, consecutive vertices of $W_i$ on a root path are at least $2^i$ apart, and every vertex has an ancestor or itself in $W_i$ within distance $8\cdot2^i$. Stop at the first $i$ with $2^i\ge L$. Round $i$ costs $O(2^i\log^* n)$, which sums to $O(L\log^* n)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rooted}]
With the grouping above, Lemma~\ref{lem:rooted} gives (D1) and (D2) with $R=O(L)$. Apply Theorem~\ref{thm:sampler} with $L=\Theta(\log n)$.
\end{proof}

\subsection{Unrooted trees}

\begin{lemma}\label{lem:oriented}
Suppose there is a set $C$ of cut vertices, any two at least $3L$ apart, and parent pointers on $T-C$ such that every component of $T-C$ is a tree oriented towards one root. Then a separated decomposition with parameters $(L,O(L))$ is computable in $O(L\log^* n)$ further rounds.
\end{lemma}

\begin{proof}
Call a vertex eligible if its distance to $C$ is more than $L$. Give each eligible vertex its nearest eligible proper ancestor as virtual parent. Along a root path the vertices within distance $L$ of one cut vertex form a subpath of at most $2L+1$ vertices, and the subpaths of different cut vertices are neither overlapping nor adjacent. So a virtual edge has real length at most $2L+2$. Run the construction of Lemma~\ref{lem:rooted} on this virtual forest, with distances measured in $T$ in the definition of $H_i$ and with $H_0$ built in the same way. Roots of $H_i$ are always selected, so level gaps are still at least $L$ and every eligible vertex has a level ancestor or itself within $16L$. An ineligible vertex has an eligible ancestor, or the root of its component of $T-C$, within distance $2L+2$. Hence consecutive levels are at most $34L$ apart, and every vertex is within $34L$ of a level ancestor or of that root.

Let $W$ be the levels together with $C$, with levels grouped as above (one top group per component of $T-C$) and each cut vertex as a group of its own. Two level groups are at distance at least $L$: within one component of $T-C$ by the argument above, and across components because the path passes a cut vertex. A level vertex is more than $L$ from every cut vertex, and cut vertices are at least $3L$ apart. Group diameters are at most $68L$ and components of $T-W$ have radius at most $34L$.
\end{proof}

\begin{lemma}\label{lem:cuts}
A set $C$ and pointers as in Lemma~\ref{lem:oriented} can be computed on every tree in $O(L\log n\cdot\log^* n)$ rounds.
\end{lemma}

\begin{proof}
Keep a virtual forest whose vertices are vertices of $T$ and whose edges stand for paths of $T$ of length less than $6L$; at the start it is $T$. One iteration does the following in every component.
\begin{enumerate}
\item An isolated vertex becomes a root and leaves.
\item Every leaf points along its virtual edge, orienting all of the corresponding path, and leaves. In a component with two vertices only the one with the larger identifier does this.
\item Call a remaining vertex small if its virtual degree is at most $2$. Each maximal connected set of small vertices is a path; let $P$ be the corresponding path in $T$, extended along the virtual edges to its big neighbours.
\begin{itemize}
\item Two big ends: if $\abs P<6L$, replace $P$ by one virtual edge between them; otherwise cut $P$.
\item One big end: if $\abs P<6L$, orient $P$ towards it; otherwise cut $P$, and the free end is the root of its segment.
\item No big end: if $\abs P<6L$, orient $P$ towards one end, which becomes a root; otherwise cut $P$, and both ends are roots of their segments.
\end{itemize}
\end{enumerate}
To cut $P$, choose cut vertices on it, at least $3L$ from both ends, with consecutive ones $3L$ to $12L$ apart and end segments of length at most $12L$; this is a ruling set on a path, computable in $O(L\log^* n)$ rounds~\cite{CV}. An end segment points towards its end of $P$, and a segment between two cuts points towards its midpoint, which becomes a root.

\emph{Rounds.} After step~2, a tree has fewer vertices of degree at least $3$ than leaves. Only the former survive step~3, and all the latter are removed, so each component loses at least half of its vertices. Cutting only splits components. So there are $O(\log n)$ iterations of $O(L\log^* n)$ rounds each.

\emph{Orientation.} Every vertex of $T$ ends as a cut vertex, a root, or with exactly one pointer along a tree edge, and every edge of $T-C$ receives a pointer. Pointers go towards vertices that leave later or towards the root of a segment, so they form no cycle. Hence every component of $T-C$ has exactly one root.

\emph{Separation.} Cut vertices on one path are at least $3L$ apart. Take two cut on different paths, and let $c$ be the one cut first (or either, if both are cut in the same iteration), on the path $P$. The other one does not lie inside $P$ or in a part removed earlier, so the route from $c$ to it leaves $P$ through an end of $P$, at distance at least $3L$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:unrooted}]
Lemmas~\ref{lem:cuts} and~\ref{lem:oriented} with $L=\Theta(\log n)$, followed by Theorem~\ref{thm:sampler}, give the claim in $O(\log^2 n\cdot\log^* n)$ rounds.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:zero}]
Apply~\cite[Theorem~6]{FJY} to the algorithm of Theorem~\ref{thm:unrooted} or Theorem~\ref{thm:rooted}, with success probability bound $1/2$.
\end{proof}

\section{Script checks}\label{sec:checks}

The scripts are in the folder \path{laif/uniform-mis-sampling-trees/sim} of \url{https://github.com/ssenge/LAIF}.

\begin{table}[ht]
\centering
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.28\textwidth}>{\raggedright\arraybackslash}p{0.66\textwidth}@{}}
\toprule
Script & What it checks\\
\midrule
\path{bern.py} & the exact integer certificate of Lemma~\ref{lem:decay}\\
\path{checks.py} & sharpness of Lemma~\ref{lem:decay}, decay on $300$ random spines, exactness of the sampler of Theorem~\ref{thm:sampler} on $40$ random trees with exact rationals\\
\path{checks2.py}, \path{lemma22.py} & Lemma~\ref{lem:support} by brute force\\
\path{checks3.py} & the oscillation bound of Theorem~\ref{thm:sampler} with interleaved groups of ports\\
\path{window.py}, \path{window5.py} & numerical search over windows; the regularity condition cannot be dropped\\
\path{pinssm.py}, \path{ssm_tv.py} & with pinned vertices next to a path, influence along it decays only slowly on examples of degree $3$\\
\path{sf_check.py} & the case check in Lemma~\ref{lem:rooted}\\
\path{decomp.py} & Lemmas~\ref{lem:cuts} and~\ref{lem:oriented} on hard tree families: separation, the pointer forest, the iteration bound; randomized level choices take the place of the colouring step\\
\bottomrule
\end{tabular}
\end{table}

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content. Claude Opus 5.5 and Claude Opus 5.6 (Anthropic) were used throughout this research: to explore approaches, to develop and check proofs, to write the check scripts, and to draft the text.

\end{document}